\documentclass[12pt,a4paper]{article}
\usepackage[margin=23mm,top=24mm,bottom=23mm,headheight=15pt,headsep=9mm,footskip=11mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,booktabs,xcolor,microtype,fancyhdr}
\usepackage[colorlinks=true,urlcolor=teal,linkcolor=teal,pdftitle={Exceptional cells in prime sign projections},pdfauthor={Tuomas Peronvuo}]{hyperref}
\definecolor{ink}{HTML}{142E43}
\definecolor{sea}{HTML}{006856}
\definecolor{muted}{HTML}{465E70}
\definecolor{pale}{HTML}{ECF5F2}
\newcommand{\heading}[1]{\par{\sffamily\bfseries\fontsize{22}{25}\selectfont\color{ink}#1\par}\vspace{2pt}}
\newcommand{\topic}[1]{\par\vspace{4pt}{\sffamily\bfseries\large\color{sea}#1\par}\nobreak}
\newcommand{\flag}[1]{\par\smallskip\begingroup\setlength{\fboxsep}{9pt}\colorbox{pale}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{\color{ink}#1}}\par\endgroup\smallskip}
\newcommand{\E}{\mathbb E}\newcommand{\PP}{\mathbb P}\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\ind}{\mathbf 1}

\begin{document}

\newcommand{\av}{\mathop{\rm av}}
\newcommand{\Fair}{\mathrm{fair}}
\newcommand{\err}{\mathcal E}
\newcommand{\diam}{\mathcal P}

\newcommand{\F}{\mathsf F}
\newcommand{\calP}{\mathcal P}
\newcommand{\calA}{\mathcal A}
\newcommand{\calE}{\mathcal E}
\newcommand{\calB}{\mathcal B}
\newcommand{\var}{\operatorname{Var}}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\Rho}{\mathcal R}
\newcommand{\dlt}{\Delta}
\newcommand{\captn}[1]{{\sffamily\small\color{muted}#1\par}}
\newcommand{\expt}{\mathbb E}
\heading{Exceptional cells in prime sign projections}
\captn{Distinct prime rows, chronological columns and a growing number of omitted coordinates}
\medskip
Let $Y=h^{C+o(1)}$, $C>2$ fixed. Sample an ordered injection of $h$
primes $p_i$ in $(Y,2Y]$ uniformly. Read in increasing order the primes
$\ell_j\equiv17\pmod{32}$ outside $(Y,2Y]$. The words are the columns
$((\ell_j/p_i))_{1\le i\le h}$ of Legendre symbols. Write $n=2^h$,
$L=\log h$, $m=T/n$, where $T$ is the number of columns read.
All logarithms are natural unless indicated.

Delete coordinates $D\subset[h]$, $|D|=k$, and put $q=2^k$, $N=n/q$.
Let $M_{D,y}(T)$ be the count of label $y$ on the remaining coordinates
and set
\[
  f_D(T)=N^{-1}\#\{y:|M_{D,y}(T)-qm|\ge qh^{-A}\}.
\]
\flag{\textbf{Theorem.} Fix $0<\rho<C/2$, $A,K>0$. There is an
$\alpha>0$ depending only on $C,\rho$ such that the following holds for
$k_{\min}/L\to\infty$ and $k_{\min}\le h^\alpha$. With probability
tending to one, simultaneously for integers $n\le T\le nh^K$ and
$k_{\min}\le k\le h^\alpha$,
\[
 \binom{h}{k}^{-1}\sum_{|D|=k} f_D(T)\le h^{-\rho k},\qquad
 \max_{|D|=k} f_D(T)\le\binom hk h^{-\rho k}.
\]
The first bound also holds for one prescribed set at each $k$.
All statements use the original prime list.}

For example, when $Y=h^{3+o(1)}$ and $k=\lceil L^2\rceil$, the fraction
is at most $\exp(-(1.5-\varepsilon)L^3)$ for a prescribed projection
and $\exp(-(.5-\varepsilon)L^3)$ for every projection at once, for
each fixed small $\varepsilon>0$. This controls errors of size $h^{-A}$
after dividing counts by $q$.

\topic{What this adds}
The earlier entropy argument treated means polynomial in $h$.
Here $q$ grows faster than every power of $h$. Both the packing
intersection bound and the number of rows tested at a time must grow.
The last page quantifies what contribution to the predicted number of
missing words can still escape this estimate. The original Poisson and
Gumbel limits remain open.

\captn{Tuomas Peronvuo \quad / \quad The companion arithmetic manuscript \emph{Missing words in the prime sign table} is bundled in the archive.}

\newpage
\heading{Arithmetic precision for larger cells}
Fix $k$ in the stated range and $T$ as on the first page. Set
$d=h-k$, $a=2^k m$, $\Delta=2^k h^{-A}$, so that
$\log a=(\log 2+o(1))k$ and $\log\Delta=(\log 2+o(1))k$. We work with a uniform
label $y$ independent of the row primes. We first prove the probability
bound for a single projection and label on a slightly reduced pool.

Use \emph{Missing words in the prime sign table} (\emph{Holes}),
Appendices A--C. We give the changes for this range. Take
$0<\sigma<(C-1)/\log 2$ fixed, for example $(C-1)/(2\log 2)$.
Write $s=\lfloor\sigma L\rfloor$. For now require $\alpha<1/8$.
The statements below hold for $h-O(k)$ exposed slots with nominal
count $\mu=T2^{-\#\text{exposed}}=\exp(O(k))$ and $\mu\ge1$.

\topic{Two estimates}
Clip counts at $\lceil e^{h/L^2}\rceil$. For any collection of
$\exp(O(k))$ fixed distinct translates of a common uniform label, the
joint falling factorial moments of the clipped counts through total
degree $s$ agree with those of independent $\Pois(\mu)$ variables up to
absolute error
\[
                       O_R(e^{-R kL})                       \tag{1}
\]
for each fixed $R$. This accuracy also applies to ordinary polynomials
of that degree with sum of absolute coefficients $\exp(O(kL))$, by
increasing $R$ before conversion. The probability of any clipping
among the chosen labels is at most $\exp(-h/L^2+O(k))$ by Markov.

For the second estimate, take a fixed number $v$ of distinct positions
hitting a common uniform label. On $l=O(k)$ additional unused primes
sampled by injection, flip each extra row by its own independent fair
sign. The expected number of ordered regular hit tuples realizing any
specified $l$ by $v$ array equals
\[
             \mu^v2^{-lv}\big(1+O_R(e^{-R kL})\big).          \tag{2}
\]
A tuple is regular as in Appendix A of \emph{Holes}. With probability
$1-n^{-\zeta+o(1)}$ for some $\zeta>0$, all hit tuples through degree
$s$ are regular. All the above estimates precede conditioning on unusual counts.

\newpage
\heading{Why the precision is available}
We specify one reduction for the entire clock. In Appendix A use
the cutoff $h^{1/4}$ for the size of a support of row primes. The
logarithm of every inducing conductor, including twists modulo 32,
is $O(h^{1/4}L)=o(\sqrt h)$. The same possible exceptional real
character can be used from $T=n$ to $nh^K$, since the logarithms
of all the final primes are $(1+o(1))\log n$. Landau uniqueness with
a fixed threshold $1-c/\sqrt h$ leaves at most one exceptional primitive
character. The odd part of its conductor fixes the support. Remove
one row prime from this support if needed. This single removal costs
$o(1)$ in the original panel law. The normalized prime sums over every
remaining nonempty support of size at most $h^{1/4}$ are
$O(e^{-c'\sqrt h})$, as in that appendix.

\topic{A check of the expansion}
Take $\sigma\log2<c'<C-1$ and use the regularity tests of
\emph{Holes} through $s'=\lfloor c'L/\log2\rfloor$. The test and
the real-character sieve estimate there only use the column list,
its endpoint and the candidate pool. The irregular proportion
$n^{-1-\zeta}$ is unchanged. For regular tuples the Cauchy bound
in Appendix B uses at most $h+O(k)$ slots. For order
$j>h/L^2$ the binomial tail remains $e^{-\Omega(h/L)}$.
In lower orders the error from restoring all tuples and allowing
repeated column indices remains $n^{-1+o(1)}$.

For $1\le j\le h^{1/4}$ at least one incident prime sum has the
preceding exponential bound, and the total cost of patterns and
choices is $\exp(O(h^{1/4}L))$. For $h^{1/4}<j\le h/L^2$
the ordered-support estimate in Appendix C, using $P=h^{C+o(1)}$
candidate primes, costs at most
\[
  \frac{\binom{h+O(k)}j}{\binom Pj}\,2^{s'j}\exp(O(L^2))
       \le h^{-(C-1-c'+o(1))j}\exp(O(L^2)).
\]
These errors are $O_R(e^{-RkL})$. This proves (2) and the analogous
regular-tuple calculation without extra rows.

The first irregular extension in Appendix C costs $n^{-\zeta+o(1)}$
since all powers of the nominal mean and number of labels there cost
$\exp(O(kL))$. The clipping argument costs an additional
$\exp(-h/L^2+O(kL))$ on regular sums. On exceptional histories the
clipped products cost at most $\exp(O(h/L))$, which the first-failure
estimate absorbs. As in that argument one bounds regular sums on the
large-count event by extending once before clipping. This proves (1).

\newpage
\heading{Packing faces with growing intersections}
Fix $0<\lambda<1/2$, put $b=\lfloor(1-\lambda)k\rfloor$,
$j_*=\lceil Bk/L\rceil$, where $B$ is a large fixed constant. Write
$D_R=M_{D,y^R}(T)-a$, where $y^R$ flips coordinates $R$ of $y$ on the
$d$ retained rows. Reindex those rows by $[d]$.

Greedily pack $b$-subsets of $[d]$ with pairwise intersection less than
$j_*$. The family size $H$ satisfies
\[
 \binom d{j_*}\binom b{j_*}^{-2}\le H\le\binom d{j_*},
 \qquad e^{Bk/2}\le H\le e^{O_B(k)}.
\]
The lower bound follows by counting the sets excluded by each selection,
the upper bound by nonrepetition of a $j_*$-subset. For the exponential
bounds use $\log b\le\alpha L$, $\alpha<1/8$ and $k/L\to\infty$.

For any desired fixed $R_0>0$, except with probability
$O(e^{-R_0 kL})$, at least half the packed sets $F$ satisfy
\[
  \left|\sum_{\substack{R\subseteq J\\ |R|\ge j_*}}
              (-1)^{|R\cap V|}D_R\right|\le \Delta b^{-3j_*}
                 \quad\text{for all }V\subseteq J\subseteq F. \tag{3}
\]
Here and below choose $B$ sufficiently large and then $\alpha$
sufficiently small.

\topic{A moment of an average}
Order the slots in each packed set and fix one of the $3^b$ patterns
$(J,V)$ in local order. Denote the signed sum by $W_F$.
In the Poisson comparison these sums are independent across packed
sets, since a shared label would require a shared $j_*$-subset.
Their even moments of order $l$ are bounded by
$l^{O(l)}(2^ba)^{l/2}$ by expanding centered Poisson moments into
partitions without singleton blocks.

Fix an even integer $K_0$ with
$K_0\lambda\log2/4>2+\log3$. Average $W_F^{K_0}$ over the packing
and subtract its Poisson comparison mean. Using clipped counts, its
norm in the largest even order $l\le s/K_0$ is at most
\[
          H^{-1/2}(2^ba)^{K_0/2}\exp(O_{K_0}(\log L)).
\]
Indeed at most $l/2$ packed sets occur in a surviving centered term,
and (1) transfers the expansion. Its coefficient cost is $\exp(O(kL))$.
The additive error can be taken smaller than any fixed power of
$H^{-l}$ by increasing the input precision.

\newpage
\heading{A deviation on all subfaces}
The comparison mean is $O_{K_0}((2^ba)^{K_0/2})$. Markov at
$e^k(2^ba)^{K_0/2}$ bounds the chance that the average exceeds
this value by $\exp(-[B\sigma/(4K_0)+o(1)]kL)$ or less.
Choose $B$ with $B\sigma/(4K_0)>R_0+1$. The union over $3^b$
patterns and the clipping error are harmless.
The fraction failing any test in (3) is then at most
\[
 3^b e^k (2^ba)^{K_0/2}\Delta^{-K_0}b^{3j_*K_0}=o(1).
\]
Indeed $\log(\Delta/\sqrt{2^b a})=(\lambda\log2/2+o(1))k$ and
$j_*\log b\le(B\alpha+o(1))k$. Impose $3B\alpha<\lambda\log2/4$.
This proves (3).

\topic{A choice from a deterministic list}
Suppose $|D_\varnothing|\ge\Delta$ and fix a successful $F$.
Maximize $b^{2|S|}|D_S|$ over $S\subset F$, $|S|<j_*$. Put
$D_*=D_S$. Then $|D_*|\ge\Delta b^{-2j_*}$ and $D_*\ge-a$.
For any $V\subseteq J\subseteq F\setminus S$,
\[
  \sum_{R\subseteq J}(-1)^{|R\cap V|}D_{S\cup R}
                   =D_*+o(|D_*|).
\]
For nonempty $R$ with $|S\cup R|<j_*$ the cost is at most
$|D_*|((1+b^{-2})^b-1)$. For the others insert the indicator that
a subset of $J\cup S$ contains $S$. Expanding it as
$\prod_{i\in S}(1-(-1)^{\ind_{i\in R'}})/2^{|S|}$ on a subset $R'$
expresses their sum as a signed average of (3).

\topic{The required event on a fixed face}
For each of the $\exp(O_B(k))$ choices of $F,S$, start afresh
with its uniform shifted label. Let $F'=F\setminus S$,
$b'=|F'|=(1-\lambda+o(1))k$. For nonempty $J\subseteq F'$ take the
positions matching that label off $J$, a set $\mathcal A_J$ of size
$M_J$. For nonempty $Q\subseteq J$ write
\[
          Z_J(Q)=\sum_{v\in\mathcal A_J}\prod_{i\in Q}(\ell_v/p_i).
\]
The former signed sums imply
$M_J=2^{|J|}a+D_*+o(|D_*|)$ and
$|Z_J(Q)|=(1+o(1))|D_*|$. Fixed target signs only change the
overall sign of the latter sum.

\newpage
\heading{A test using unused primes}
Let $\beta=\lambda\log2/2$. By further requiring
$4B\alpha<\lambda\log2/2$, the preceding estimates force the event
$\mathcal E$ that on every such $J,Q$,
\[
   M_J>0,\qquad
   |Z_J(Q)|/M_J\ge\max\{e^{-2k},e^{\beta k/2}/\sqrt{M_J}\}.    \tag{4}
\]
Indeed $M_J\ll 2^ba+|D_*|$ and
$|D_*|^2/(2^ba)\ge\exp((\lambda\log2-4B\alpha-o(1))k)$.
In detail, if $|D_*|\le2^ba$ then $|D_*|/(2^ba)\ge
\exp(-[(1-\lambda)\log2+2B\alpha+o(1)]k)$. Above $2^ba$
the relative bound is immediate and $|Z_J(Q)|^2/M_J\gg |D_*|$.

Fix this face and order its $b'$ slots. A signed row is the pair of its
prime and its shifted target sign. Expose all signed rows among the $d$
retained coordinates outside $F'$, then $t$ slots of $F'$ in order. Write $J$ for those left and
$\mathcal A=\mathcal A_J$, $M=M_J$. Let $\calP_t$ be the unused pool
of size $P_t=h^{C+o(1)}$. For a subset $I$ of positions let
$v_I(p)=\prod_{i\in I}(\ell_i/p)$.

\topic{Near orthogonality at each exposure}
Fix small $0<\epsilon<C/4$. For each desired $R_0$ as above,
except with probability $O(e^{-R_0 kL})$, simultaneously at every
prefix and for distinct pairs $I,I'$ of positions in $\mathcal A$,
\[
       |\langle v_I,v_{I'}\rangle_{\calP_t}|
                           \le h^{-C/2+\epsilon/4}.             \tag{5}
\]
The inner product uses uniform probability. The symmetric difference
has size $v=2$ or $4$. For these sizes sum the $2s_1$ powers of
the pool means over regular ordered hit tuples, $s_1=\lceil Gk\rceil$.
Expanding with replacement and grouping equal primes gives, by (2),
an expected sum bounded by
\[
   (2^{|J|}a)^v(2s_1)^{2s_1} P_t^{-s_1}+O_R(e^{-R kL}).
\]
Indeed distinct representatives are a uniform injection, and the extra
row flips cancel since $v$ is even. A singleton prime gives zero fair
mean. Otherwise there are at most $s_1$ representatives.
The array errors can be made arbitrarily small before summation.
Irregular hits cost $n^{-\zeta+o(1)}$. After Markov the exponent
of the main term is at most
$-(\epsilon/2-2\alpha-o(1))s_1L$.
Take $\alpha<\epsilon/8$, then $G$ sufficiently large and $R$ larger
still. Summing over prefixes proves (5) before any conditioning.

\newpage
\heading{Why a growing block can be used}
At any prefix satisfying (5) with $M>0$, take a distribution $\nu$
on $\calP_t$ with $\max_p\nu(p)\le D_0 h^{-C/2-\epsilon}$ for a fixed
$D_0$. Write $f=P_t\nu$, so $\|f\|_2^2\le D_0 P_t h^{-C/2-\epsilon}$.
If $R$ pairs satisfy $|\langle f,v_I\rangle|>h^{-\epsilon/4}$, their
Gram matrix gives
\[
 R h^{-\epsilon/2}\le(1+R h^{-C/2+\epsilon/4})D_0 P_t h^{-C/2-\epsilon}.
\]
Thus $R\le h^{C/2}$ eventually. Indeed the coefficient of $R$ on
the right is at most $h^{-3\epsilon/4+o(1)}$.

Choose $g=\lceil G_1 k/L\rceil$ with $G_1>24/\epsilon$.
For independent $p'_1,\ldots,p'_g$ from $\nu$, let
\[
 V=M^{-1}\sum_{v\in\mathcal A}\prod_{i=1}^g(\ell_v/p'_i).
\]
Expanding the square shows that
$\E V^2\le (1+2h^{C/2})/M+h^{-\epsilon g/4}$ since the diagonal
contributes $1/M$ and the exceptional pairs contribute at most
$2h^{C/2}/M^2$. Therefore, for some $c>0$,
\[
 \PP\{|V|\ge \max(e^{-2k},e^{\beta k/2}/\sqrt M)\}
 \le (1+2h^{C/2})e^{-\beta k}+e^{4k}h^{-\epsilon g/4}
 \le e^{-ck}.                                               \tag{6}
\]

\topic{Looking for a subset of light rows}
Condition now on $\mathcal E$. Given a history let $\pi_t$ be the
conditional next signed row law. Call a signed atom light when its
probability is at most $h^{-C/2-\epsilon}$. Fix $0<\delta<1$.
If light atoms have mass at least $\delta$, look at the next
$u=\lceil 2g/\delta\rceil$ signed rows whenever that many remain.
Exchangeability gives an expected number of light rows at least
$\delta u$. With probability at least $\delta/2$, there are at
least $g$ of them, since otherwise the expectation is at most
$g-1+u\PP\{\text{at least }g\}$.

All subsets of these rows pass (4) under the conditional law.
Under $\pi_t^{\otimes u}$, on any specified $g$ light slots the prime
law after conditioning on lightness satisfies the hypothesis of (6)
with $D_0=2/\delta$. A union bound over the choices costs at most
$2^u=e^{o(k)}$. This avoids the small probability of drawing $g$
prescribed light atoms in succession.

\newpage
\heading{The entropy calculation}
It suffices to work on subsequences with
$\PP(\mathcal E)\ge e^{-R_1 kL}$ for fixed $R_1>C$.
Use $R_0>R_1+2$ above. Thus (5) holds with conditional probability
$1-o(1)$. Write $O$ for the outside signed rows, $X_1,\ldots,X_{b'}$
for those in $F'$, and $\mathcal H_t=(O,X_1,\ldots,X_t)$.
All entropies on this page refer to the law conditioned on $\mathcal E$.
The remaining signed rows are exchangeable at every prefix because
(4) tests all $J,Q$.

Put $H_t=H(X_{t+1}\mid\mathcal H_t)$ and let $D_t$ be the relative
entropy of the joint conditional law of the next $u$ rows with respect
to $\pi_t^{\otimes u}$. The chain rule and exchangeability give
\[
 \E D_t=\sum_{i=0}^{u-1}(H_t-H_{t+i}),\quad
 \sum_{t=0}^{b'-u}\E D_t\le\binom u2\log(2P)=O(u^2L).
\]
The last inequality telescopes separately for each $i$, with
$P$ the size of the reduced pool.

At prefixes satisfying (5) with light mass at least $\delta$, project
to the event that some $g$ light slots pass the test. The two
probabilities are at least $\delta/2$ and at most
$2^u e^{-ck}\le e^{-ck/2}$, respectively. Binary relative entropy
gives $D_t\ge c\delta k/4-\log2$. Hence the expected number of such
prefixes is $O(u^2L/k)=O(k/L)=o(k)$. The final $u$ slots and failures
of (5) also cost $o(k)$ in expectation.

At other histories at most $h^{C/2+\epsilon}$ atoms are heavy, so
$H(\pi_t)\le\log2+(C/2+\epsilon)L+\delta\log(2P)$.
The original signed face given $O$ is uniform on
$2^{b'}(P-d+b')_{b'}$ outcomes, using falling factorials.
The relative entropy of the conditioned law against the original
law is $-\log\PP(\mathcal E)$. Dropping its outside part gives
\[
 \begin{split}
 -\log\PP(\mathcal E)
   &\ge\log(2^{b'}(P-d+b')_{b'})-\sum_{t=0}^{b'-1}H_t\\
   &\ge b'L(C/2-\epsilon-\delta C-o(1)).
 \end{split}
\]
Choose $\lambda,\epsilon,\delta$ sufficiently small so that
$(1-\lambda)(C/2-\epsilon-\delta C)>\rho$, then choose the remaining
constants and $\alpha$ in the order above. The union over
$\exp(O_B(k))$ choices of face and shifted label preserves a strict
margin above $\rho$.

\newpage
\heading{Uniformity over the clock and the rows}
For each $k,D,T$, on the reduced pool, the preceding argument gives
\[
                 \E f_D(T)\le h^{-\rho'k}                    \tag{7}
\]
for some $\rho'>\rho$, also if we divide the threshold in $f_D$ by
two. Indeed the probability for an independent uniform label equals
the expected fraction. All estimates are uniform by the indicated
bounds, or by applying the proof to any offending sequence.

Use a grid of times including the endpoints with step at most
$nh^{-A}/4$ and $O(h^{K+A})$ entries. If a label satisfies the
halved tolerance at adjacent grid points, monotonicity of its count
gives the full tolerance throughout that interval. By exchangeability
the average of $f_D$ over all $D$ of size $k$ has the same expectation
as a single such fraction. Apply Markov to both with a strict margin
in the exponent. The grid size, the choices of $k$ and the factor two
for adjacent points are absorbed by the margin. The maximum is
bounded by the sum. Finally restore the original pool, paying the
single $o(1)$ probability of sampling its possible omitted prime.
This proves the theorem.

\topic{Continuations chosen after the prefix}
The same estimate applies to a prime row chosen on the basis of
observed counts, with a precise limit on how many such choices
are allowed. Fix $0<\xi<1/3$ and
\[
                 0<\tau<\tfrac{C}{2}(1-3\xi).
\]
Choose $\alpha>0$ sufficiently small for this margin. Expose a
prescribed prefix of $h-k$ actual rows. There is a deterministic
set of at most one candidate prime to exclude from further choices,
the same for all times. With probability tending to one, all but an
$h^{-\tau k}$ fraction of the prefix labels $y$ satisfy the following
property simultaneously for the whole clock.

\flag{Adjoin \emph{any} $j\le\xi k$ distinct unused permitted primes,
in any order, and take \emph{any} of the $2^j$ signs $z$ on these rows.
The resulting count satisfies
\[
          \big|2^{-(k-j)} M_{y,z}(T)-m\big|\le h^{-A}.
\]
The same exceptional set of prefix labels works for every one of
these choices. In particular the row choices may depend on $y$.}

\newpage
\heading{Contributions from exceptional labels}
For the continuation statement work first on the reduced pool.
Given the prefix, count the fraction of labels failing for any
ordered continuation of length $j$, any appended signs and any time.
The number of possible ordered continuations is deterministic.
Averaging over them gives the uniform injection on $h-k+j$ rows.
For a fixed continuation, the fraction of prefix labels with a bad
descendant at a grid point is at most $2^j$ times the bad fraction
on the extended panel. Apply (7) for $k-j$, lowering $k_{\min}$ to
$\lfloor(1-\xi)k_{\min}\rfloor$. For any $\rho_0<C/2$ with sufficient
margin and corresponding $\alpha$, the total expected fraction is
at most
\[
 h^{O(1)}\sum_{0\le j\le\xi k}
                 P^j 2^j h^{-\rho_0(k-j)}
    \le h^{-[\rho_0(1-\xi)-C\xi-o(1)]k}.
\]
Take $\rho_0$ close enough to $C/2$ and apply Markov over $k$.
Restore the possible omitted prime in the original sample as before.
For continuations restricted to the sampled panel, the chance that
even one sampled row is excluded tends to zero.

\topic{At the proposed completion time}
Take $m=\log n+x+O(1/n)$ with fixed $x$. For $0<\tau<\rho<C/2$
and a prescribed projection let
\[
  W_D=\sum_{y:\ M_{D,y}<q(m-\tau kL)}
                    q(1-1/q)^{M_{D,y}} .
\]
Then, writing $\lambda=e^{-x}$, in the original model
\[
     \sum_y q(1-1/q)^{M_{D,y}}=\lambda+W_D+o_{\PP}(1).       \tag{8}
\]
Indeed on the good labels the weights are uniformly
$(\lambda+o(1))/N$ since $m/q=o(1)$. The exceptional labels above
the cutoff contribute at most
$(\lambda+o(1))h^{-(\rho-\tau)k}$. The same statement holds on
every projection simultaneously when $\tau<\rho-1$ and $\rho>1$,
by $\binom hk\le h^k$.

\flag{The extreme deficit in (8) is at least $\tau k\log h$ after
division by $q$. The proof does not show that $W_D$ vanishes. It
also does not evaluate the effect of using the final actual rows
in place of independent signs. Both issues matter at the original
clock.}

\newpage
\heading{Parameter choices and proof dependencies}
\topic{One choice for the cubic pool}
Take $C=3$, $\rho=1.4$, $\sigma=1$, $\lambda=.02$,
$\epsilon=.02$, $\delta=.01$. Here $\lambda$ denotes the packing
parameter from (3), independently of the intensity in (8).
Then $(1-\lambda)(C/2-\epsilon-\delta C)=1.421$.
We may take $R_1=4$, $R_0=7$, $K_0=1000$, $B=40000$,
$\alpha=10^{-9}$, $G=4000$ and $G_1=1300$. These deliberately
conservative choices demonstrate the order of quantifiers. They
are not intended to give a practical finite threshold.

With $k=\lceil(\log h)^2\rceil$ the result holds
eventually as $h\to\infty$ for any fixed admissible positive
$\alpha$. With $\xi=1/4$, $\rho_0=1.4$, the exponent before Markov
in the continuation proof is $0.30+o(1)$. Thus one can use
$\tau=0.29$ for a common exceptional fraction of prefix labels when
testing every possible continuation through a quarter of the
remaining coordinates.

\topic{Earlier arguments used here}
\emph{Missing words in the prime sign table} (Tuomas Peronvuo, 1 January 2027),
Sections 1--3 and Appendices A--C, supplies the arithmetic expansion
and the construction of the nearby root. Its Appendix F lists
the large sieve and possible exceptional zero results. The source,
PDF and replay are bundled in the \texttt{prior} directory.

\emph{Prime coverage across two time scales} (Tuomas Peronvuo, 1 January 2027),
pages 2--8, gives the entropy method when the means are polynomial
in $h$. In that range one can prescribe a fixed number of light
slots. Here that number grows. Searching for the light slots inside
a larger block preserves a fixed probability under the conditional
law and costs only $\exp(o(k))$ in the independent comparison.

\emph{An unconditional bound for full coverage} (Tuomas Peronvuo, 27 December
2026), Theorems A--B, treats much larger omissions, of order
$h/\log h$, with a lower bound for every label. The present estimate
covers smaller omissions and allows an exceptional fraction.

\topic{Scope of the checks}
The accompanying program verifies strict parameter inequalities,
the finite face identities, the entropy bound on exchangeable
examples and the counting rule for continuations. The probability
estimates and limits rest on the proof.
\end{document}